\documentclass[11pt,letterpaper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\N}{\mathbb N}

\newcommand{\eps}{\varepsilon}

\newcommand{\A}{\mathsf A}
\newcommand{\B}{\mathsf B}
\newcommand{\Cc}{\mathsf C}
\newcommand{\D}{\mathsf D}
\newcommand{\alphabet}{\mathcal A}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\rec}{\operatorname{rec}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\len}{\ell}
\title[Ergodicity for odd smooth alphabets]{An ergodic classification of smooth type subshifts\newline over odd two-letter alphabets}
\author{Will Howe}
\email{howew@purdue.edu}
\author{Grant Huffman}
\email{huffma97@purdue.edu}
\author{Jensen Kohlmeyer}
\email{jenwin@purdue.edu}
\author{Liam Kruer}
\email{kruerl@purdue.edu}
\thanks{Prepared with AI assistance from OpenAI Codex in mathematical exploration,
checking, and manuscript preparation.}
\date{November 7, 2026}

\begin{document}
\begin{abstract}
Fix distinct positive odd integers $\alpha<\beta$. We classify the invariant
probability measures of the smooth subshifts obtained by prescribing the
successive run types. Every such subshift is uniquely ergodic if $\alpha\ge3$
or $\{\alpha,\beta\}=\{1,3\},\{1,5\}$. For $\alpha=1$ and $\beta\ge7$,
unique ergodicity holds exactly for directives containing infinitely many
zeros; every other directive gives precisely two ergodic measures. The proof
combines a two-dimensional frequency recursion with recognized run
decompositions and explicit control of the density of decomposition boundaries.
\end{abstract}
\maketitle

\section{Statement and scope}

Let $S$ denote the left shift on a space of bi-infinite words. If every maximal
constant run of a word $x$ is finite, its derivative $\Delta x$ is the word of
successive run lengths. Index it so that $(\Delta x)_0$ is the length of the
run containing $x_0$. A word on $\{\alpha,\beta\}$ is \emph{smooth} if every
iterated derivative is defined and is again a word on $\{\alpha,\beta\}$.
Write $X$ for the space of these words.

The recoding of $x\in X$ records its runs with the four letters
\[
 \A=\alpha^\alpha,\qquad \B=\beta^\alpha,\qquad
 \Cc=\alpha^\beta,\qquad \D=\beta^\beta.
\]
Here $c^r$ means a run of color $c$ and length $r$. Let $Y=\rec(X)$, with
the letter at zero encoding the run containing $x_0$. Denote the color and
length of a recoded letter by $\col$ and $\len$, respectively. Thus
\[
 \col(\A)=\col(\Cc)=\alpha,\quad
 \col(\B)=\col(\D)=\beta,\quad
 \len(\A)=\len(\B)=\alpha,\quad
 \len(\Cc)=\len(\D)=\beta.
\]

In a word $y\in Y$, form the maximal consecutive groups having the same
value of $\len$. Each group has $\alpha$ or $\beta$ letters, and the common
length alternates from one group to the next. Since these numbers are odd,
the first colors of consecutive groups also alternate. We say that $y$,
and its underlying ordinary word, has \emph{type zero} if a group of common
length $\alpha$ starts in color $\alpha$, and \emph{type one} if it starts in
color $\beta$. The choice is the same at every such group. Reading a group
as one run gives the recoding of the derivative; denote this operation on
$Y$ also by $\Delta$. For $\tau\in\{0,1\}^{\N}$, put
\[
 Y_\tau=\{y\in Y:\operatorname{type}(\Delta^j y)=\tau_j
                    \text{ for every }j\ge0\},\qquad
 X_\tau=\{x\in X:\rec(x)\in Y_\tau\}.
\]

The type construction and unique ergodicity for $\{1,3\}$ are due to
Jamet, Marcovici, Poirier and de la Rue
\cite[Theorem 3.1, Corollary 3.2]{JMPdR}. Their Problem 2 asks about the
corresponding frequency question for general odd two-letter alphabets. We
use their run recoding and prove the following classification. The statement
concerns odd alphabets only; it makes no assertion about the classical
alphabet $\{1,2\}$.

\begin{theorem}\label{thm:classification}
Let $\alpha<\beta$ be positive odd integers and let
$\tau\in\{0,1\}^{\N}$. The spaces $X_\tau$ and $Y_\tau$ are nonempty compact
subshifts. Their ergodic classification is as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\alpha\ge3$, or if $(\alpha,\beta)=(1,3)$ or $(1,5)$, both
subshifts are uniquely ergodic for every $\tau$.
\item Suppose $\alpha=1$ and $\beta=2m+1$ with $m\ge3$. Both subshifts are
uniquely ergodic if and only if $\tau$ contains infinitely many zeros.
If $\tau$ is eventually one, each subshift has exactly two ergodic invariant
Borel probability measures.
\end{enumerate}
In the uniquely ergodic cases the frequency of every finite word converges
uniformly over all long intervals and all words of the given subshift.
For $\alpha=1$, $\beta=2m+1$, $m\ge3$, and $\tau=1^\infty$, the two recoded
letter-frequency vectors, in the order $\A,\B,\Cc,\D$, are
\begin{equation}\label{eq:two-vectors}
 \left(\frac{\lambda-1}{2\lambda},\frac12,
              \frac1{2\lambda},0\right),\qquad
 \left(\frac14,\frac{m+2}{4m},\frac14,\frac{m-2}{4m}\right),
 \qquad \lambda=\frac{1+\sqrt{1+4m}}2.
\end{equation}
The corresponding ordinary-symbol means are $\lambda$ and $m$.
\end{theorem}

\section{Recognized expansions and bounded towers}

Set $p=(\alpha-1)/2$ and $q=(\beta-1)/2$. The two expansions associated with
the types are
\begin{equation}\label{eq:substitutions}
\begin{array}{c|cccc}
 &\A&\B&\Cc&\D\\ \hline
\varphi_0&\A(\B\A)^p&\D(\Cc\D)^p&\A(\B\A)^q&\D(\Cc\D)^q\\
\varphi_1&\B(\A\B)^p&\Cc(\D\Cc)^p&\B(\A\B)^q&\Cc(\D\Cc)^q
\end{array}
\end{equation}
and $|\varphi_i(a)|=\len(a)$. The expansions in
\eqref{eq:substitutions} agree with the general-alphabet construction of
\cite[Section 5.2]{JMPdR}.

\begin{lemma}\label{lem:recognition}
The sets $X$ and $Y$ are nonempty compact subshifts. Finite type-prefix
conditions are clopen relative to these spaces. For every $i\in\{0,1\}$,
expansion by $\varphi_i$ maps $Y$ into its type-$i$ part and satisfies
$\Delta\varphi_i(y)=y$ when the origin is a group beginning. Conversely,
every type-$i$ word is a shift of $\varphi_i(\Delta y)$, with the group
boundaries uniquely determined. Every $X_\tau$ and $Y_\tau$ is nonempty.
\end{lemma}

\begin{proof}
The condition that the first derivative is defined and has its letters in
$\{\alpha,\beta\}$ is closed: runs longer than $\beta$ are forbidden, and
the lengths of all shorter complete runs must belong to the alphabet.
On this closed set the derivative, with the specified origin convention,
is continuous. Indeed, a finite window in its output is determined by a
finite window in the input, because runs have length at most $\beta$.
Induction proves that having the first $r$ derivatives in the alphabet is
a closed condition. It is nonempty: start with any bi-infinite word on the
alphabet and integrate $r$ times, using alternating run colors. These
closed sets are nested, so compactness gives $X\ne\varnothing$.
The derivative of a translate differs from a translate of the derivative
only by its origin index. Hence $X$ is shift invariant.

Recoding is continuous on $X$, again because runs have bounded length.
Every translate of a recoding is obtained by moving the origin to a suitable
run of its ordinary word. Consequently $Y$ is compact and shift invariant.
In a recoded word the colors alternate. The list of its lengths is the
ordinary derivative, so its maximal equal-length groups have sizes
$\alpha$ or $\beta$. Their common lengths alternate; their first colors
alternate because their sizes are odd. This proves that the type is
well-defined. The group containing zero, together with its neighboring
groups, determines the type in a bounded window. Iterating the same
argument proves the assertion about finite prefixes.

If an upper letter has color $\alpha$ and length $r$, its lower group has
common length $\alpha$ and has $r$ alternating letters. Its initial color
is selected by the type. The same description, with the opposite initial
color, applies to an upper letter of color $\beta$. This is exactly
\eqref{eq:substitutions}. The last color in each group is its first color,
so adjacent groups fit with alternating colors. Decoding the expansion
therefore gives an ordinary word whose derivative is the ordinary word
underlying the input. In particular it is smooth. The lower groups are
recognized by changes in $\len$, and decoding them recovers the input.

For every finite binary word $t_0\cdots t_{r-1}$, expand any word of $Y$
by $\varphi_{t_0}\cdots\varphi_{t_{r-1}}$. The result has this type prefix.
The associated nonempty compact prefix sets are nested along any directive
$\tau$, proving $Y_\tau\ne\varnothing$. Decoding gives the corresponding
assertion for $X_\tau$.
\end{proof}

We record the measure-theoretic consequence of recognition explicitly.
If $Z$ is a compact subshift and $r:Z\to\{1,\ldots,R\}$ is a continuous
integer roof, its discrete tower is
\[
 Z^r=\{(z,j):0\le j<r(z)\},\qquad
 T(z,j)=\begin{cases}(z,j+1),&j+1<r(z),\\(Sz,0),&j+1=r(z).
                  \end{cases}
\]

\begin{lemma}\label{lem:tower}
Invariant probability measures of $(Z,S)$ and $(Z^r,T)$ correspond
bijectively. The correspondence preserves ergodicity and hence the number
of ergodic measures. It sends $\nu$ to the measure determined by
\begin{equation}\label{eq:tower-measure}
 \int F\,d\widehat\nu
 =\frac{1}{\int r\,d\nu}
   \int_Z\sum_{j=0}^{r(z)-1}F(z,j)\,d\nu(z).
\end{equation}
For every directive $\tau$, $Y_\tau$ is conjugate to the tower over
$Y_{S\tau}$ with roof $\len$, via expansion by $\varphi_{\tau_0}$.
Also $X_\tau$ is conjugate to the tower over $Y_\tau$ with roof $\len$,
via ordinary run decoding.
\end{lemma}

\begin{proof}
Formula \eqref{eq:tower-measure} is invariant because the terms at interior
levels telescope under $T$ and the remaining base terms agree by
$S$-invariance. Conversely, the restriction of a $T$-invariant probability
to the base $\{j=0\}$, normalized to mass one, is invariant under its return
map $S$. Every tower point returns to the base within $R$ steps. Invariance
therefore determines all the other levels from the base and gives
\eqref{eq:tower-measure}. Invariant sets in the tower correspond, up to
null sets, to invariant sets in the base, proving the ergodicity assertion.

For expansion, associate $(y,j)$ with the shift by $j$ of the expansion
whose zero starts $\varphi_{\tau_0}(y_0)$. The group recognition in
Lemma~\ref{lem:recognition} provides the inverse: locate the group containing
zero, decode the groups, and record zero's offset in that group. Both maps
are continuous and intertwine the transformations. Ordinary run boundaries
give the same proof for the second conjugacy.
\end{proof}

\section{The frequency recursion}

Because colors alternate, every limit of recoded letter frequencies has
the form
\[
 (a,b,\tfrac12-a,\tfrac12-b),\qquad 0\le a,b\le\tfrac12.
\]
Write
\begin{equation}\label{eq:coordinates}
 u=2(a+b)-1,\qquad v=2(b-a),\qquad
 L=\frac{\alpha+\beta}{2},\qquad B_* =\frac{\beta-\alpha}{2}.
\end{equation}
The frequency square becomes the diamond
$\mathcal D=\{(u,v):|u|+|v|\le1\}$. The mean expansion length is
$d=\beta-(\beta-\alpha)(a+b)=L-B_*u$. Counting the letters in
\eqref{eq:substitutions}, the first two output frequencies for $\varphi_0$
have numerators
\[
 \frac{\beta+1}{4}-B_*a,\qquad
 \frac{\beta-1}{4}-B_*a
\]
and common denominator $d$. For $\varphi_1$ the two numerators are
exchanged. Thus the maps in the coordinates \eqref{eq:coordinates} are
\begin{equation}\label{eq:H}
 H_\sigma(u,v)=\left(\frac{B_*v}{L-B_*u},
                         \frac{\sigma}{L-B_*u}\right),
 \qquad \sigma=\begin{cases}-1,&\text{type }0,\\+1,&\text{type }1.
                         \end{cases}
\end{equation}
These formulas follow directly from the substitutions; in particular the
two type maps have opposite second coordinates.

The denominator is at least $L-B_*=\alpha>0$ on $\mathcal D$, and
\[
 L-B_*u-B_*|v|\ge\alpha\ge1.
\]
Hence both maps preserve $\mathcal D$. On its positive part
$\mathcal D_+=\{u,v\ge0:u+v\le1\}$, $H_+$ is coordinatewise increasing,
and
\begin{equation}\label{eq:comparison}
 |H_\sigma(u,v)|\le H_+(|u|,|v|)
\end{equation}
coordinatewise. This comparison may be iterated.

\begin{definition}
A compatible frequency chain for a directive $\tau$ is a sequence
$z_j\in\mathcal D$, $j\ge0$, satisfying
\begin{equation}\label{eq:chain}
 z_j=H_{\sigma_j}(z_{j+1}),\qquad \sigma_j=2\tau_j-1.
\end{equation}
\end{definition}

\begin{lemma}\label{lem:chains}
Limits of empirical letter-frequency vectors in arbitrary intervals whose
lengths tend to infinity in words of $Y_\tau$ give compatible frequency
chains after passage to a subsequence. If every compatible chain has the
same value at depth zero, all letter frequencies converge uniformly over
these intervals and words.
\end{lemma}

\begin{proof}
At depth $j$, discard the two possible partial depth-$j$ tiles at the
interval endpoints and take the associated interval in $\Delta^j y$.
Every such tile has length at most $\beta^j$. Therefore this upper interval
has length tending to infinity for fixed $j$. A diagonal subsequence makes
its four empirical letter frequencies converge at every depth. Colors
alternate, so the limits have the required form. At two consecutive depths
the lost endpoint tiles contribute a bounded error, and the substitution
counts give \eqref{eq:chain}. If uniform convergence at depth zero failed,
there would be a sequence of intervals with frequency vectors staying a
fixed distance from the asserted common limit. The same extraction would
give a different compatible value, a contradiction.
\end{proof}

\section{Uniqueness of compatible frequencies}

\subsection{The case \texorpdfstring{$\alpha\ge3$}{alpha at least three}}

For any two maps and any input in $\mathcal D$, the absolute first
coordinate of the composition is
\[
 \frac{B_*}{L(L-B_*u)-B_*^2v}\le\frac{B_*}{\alpha L}<\frac1\alpha.
\]
To check the inequality, when $u\ge0$ use $v\le1-u$ to bound the
denominator below by
$\alpha\beta-\alpha B_*u\ge\alpha L$. When $u<0$, use $v\le1+u$
to bound it below by $\alpha\beta$. Put
\[
 c=1-\frac1\alpha,\qquad d_0=L-\frac{B_*}{\alpha}
                                  =\alpha+cB_*.
\]
Every threefold image is contained in
\[
 R_\alpha=\{(u,v):|u|\le1/\alpha,\ |v|\le1/d_0\}.
\]
This rectangle is invariant: the second coordinate bound is immediate,
and
\[
 \frac{B_*}{d_0^2}\le\frac{1}{4\alpha c}\le\frac1\alpha.
\]
The first inequality follows by maximizing $t/(\alpha+ct)^2$ over $t\ge0$.
On this rectangle the absolute Jacobian is bounded entrywise by
\begin{equation}\label{eq:alpha-jacobian}
 J=\begin{pmatrix}B_*^2/d_0^3&B_*/d_0\\B_*/d_0^2&0\end{pmatrix}.
\end{equation}
If $e=B_*^2/d_0^3$, its characteristic polynomial is $r^2-er-e$, and
\[
 e\le\frac4{27\alpha c^2}\le\frac19.
\]
Thus its positive eigenvalue $r$ is less than one. If $w$ is a positive
right eigenvector, the norm $\max_i|z_i|/w_i$ makes both maps
$r$-Lipschitz on $R_\alpha$, by the mean-value inequality and
\eqref{eq:alpha-jacobian}. Every point in a compatible chain lies in this
rectangle, since it is a threefold image of later points. Comparing two
chains through arbitrarily many levels gives distance at most
$r^n\diam(R_\alpha)$ at any fixed depth. Their values therefore coincide.

\subsection{The alphabet \texorpdfstring{$\{1,3\}$}{\{1,3\}}}

Here $L=2$, $B_*=1$. The same twofold-image estimate gives $|u|\le1/2$;
after one further map $|v|\le2/3$. The rectangle
\[
 R_{1,3}=[-1/2,1/2]\times[-2/3,2/3]
\]
is invariant, because the image satisfies $|u|\le4/9$ and $|v|\le2/3$.
Its absolute Jacobian is bounded by
\[
 \begin{pmatrix}8/27&2/3\\4/9&0\end{pmatrix}.
\]
The characteristic polynomial is $r^2-(8/27)r-8/27$; its positive root
is less than one. The preceding weighted-norm argument proves uniqueness
of compatible chains. This also supplies a direct proof of the frequency
contraction needed for the already known $\{1,3\}$ case.

\subsection{The critical alphabet \texorpdfstring{$\{1,5\}$}{\{1,5\}}}

Here $L=3$, $B_*=2$. We first show that $H_+^n$ converges uniformly on
$\mathcal D_+$ to $(1/2,1/2)$. For a point of $\mathcal D_+$ put
\[
 p_0=\tfrac12-u,\quad q_0=\tfrac12-v,\quad s_0=p_0+q_0\ge0.
\]
Iteration gives
\[
 p' =\frac{p/2+q}{1+p},\qquad s'=\frac{s}{1+p}.
\]
For $s>0$, the quotient $r=p/s$ satisfies
$r'=1-r/2$, while $1/s'=1/s+r$. Summing these recurrences yields
\begin{align*}
 c_n&=\frac23\bigl(1-(-1/2)^n\bigr),\\
 D_n&=1+\frac23ns_0+c_n(p_0-2s_0/3),\\
 s_n&=\frac{s_0}{D_n},\qquad
 p_n=\frac23s_n+
       \frac{(-1/2)^n(p_0-2s_0/3)}{D_n}.
\end{align*}
The identities extend continuously to $s_0=0$. On $\mathcal D_+$,
$|p_0-2s_0/3|\le1/2$ and $0\le c_n\le1$. Consequently
\[
 D_n\ge\tfrac12+\tfrac23ns_0,\qquad
 0\le s_n\le\frac{3}{2n}\quad(n\ge1),
\]
and the second term in $p_n$ is bounded in absolute value by $2^{-n}$.
Both $p_n$ and $q_n=s_n-p_n$ tend uniformly to zero.

By \eqref{eq:comparison}, every compatible chain lies in
$R=[-1/2,1/2]^2$. This rectangle is invariant. On it the absolute Jacobian
is bounded by
\[
 \begin{pmatrix}1/2&1\\1/2&0\end{pmatrix}.
\]
Both maps are therefore nonexpanding in
$\|(x,y)\|_* =\max(|x|,2|y|)$. They strictly decrease the distance
between distinct points. Indeed, on the part $u<1/2$ the derivative norm
is strictly smaller than one. Any joining segment with a point in that
part has a subsegment of positive length there, so integration of the
derivative gives a strict inequality. The only remaining segments lie
on $u=1/2$; an input difference $(0,t)$ then has output difference
$(t,0)$, decreasing this norm by a factor of two.

For each $\eps>0$, compactness of the pairs in $R$ at distance at least
$\eps$ gives a number $\rho_\eps<1$ bounding both distance ratios there.
If the images of a pair under $n$ successive maps have final distance
at least $\eps$, all preceding distances are at least $\eps$ by
nonexpansion. The final distance is then at most
$\rho_\eps^n\diam_*(R)$, a contradiction for large $n$. All composition
diameters shrink to zero, proving uniqueness of compatible chains.

\subsection{The alphabets \texorpdfstring{$\{1,2m+1\}$, $m\ge3$}{\{1,2m+1\}, m at least three}}

Now $L=m+1$ and $B_*=m$. A minus map followed by any two maps sends
$\mathcal D$ into the region
\begin{equation}\label{eq:reset}
 |u|\le\frac{m}{2m+1},\qquad |v|\le\frac1{m+1}.
\end{equation}
For verification, every single image satisfies $|u_1|\le m/(m+1)$.
After the minus map $v_1<0$, so the next first coordinate is negative
and the next second coordinate has absolute value at most
$(m+1)/(2m+1)$. Applying the third map gives \eqref{eq:reset}.
The absolute values in \eqref{eq:reset} belong to $\mathcal D_+$ with
slack $1-u-v\ge1/4$.

The positive map is the projective action of
\[
 P=\begin{pmatrix}0&m&0\\0&0&1\\-m&0&m+1\end{pmatrix}.
\]
Its characteristic polynomial is $(t-m)(t^2-t-m)$. Its other eigenvalues
$\lambda_\pm=(1\pm\sqrt{1+4m})/2$ have modulus less than $m$.
Right and left eigenvectors at $m$ are
\[
 r=(1/m,1/m,1)^{\mathsf T},\qquad l=(-1,-1,1),
 \qquad lr=1-2/m>0.
\]
For $z=(u,v)\in\mathcal D_+$ of slack at least $1/4$, the coefficient of
the leading projection of $(u,v,1)^{\mathsf T}$ is
$(1-u-v)/(1-2/m)$, bounded away from zero. Since the three eigenvalues
are distinct, diagonalization proves, uniformly on this compact region,
\begin{equation}\label{eq:positive-limit}
 H_+^n(z)\longrightarrow(1/m,1/m).
\end{equation}

Suppose that $\tau$ contains infinitely many zeros. In a compatible
chain, take a minus map arbitrarily far beyond a fixed depth $j$.
That map and its next two outer maps give \eqref{eq:reset}. Apply
\eqref{eq:comparison} for all remaining outer maps down to depth $j$.
As the chosen minus recedes, \eqref{eq:positive-limit} gives
$|u_j|,|v_j|\le1/m$. Thus the whole chain belongs to the invariant
rectangle $R_m=[-1/m,1/m]^2$. There the absolute Jacobian is bounded by
\[
 \begin{pmatrix}1/m&1\\1/m&0\end{pmatrix}.
\]
Its positive eigenvalue is less than one, since its characteristic
polynomial has value $1-2/m>0$ at one. The weighted-norm argument again
proves uniqueness of compatible chains.

\section{From letter frequencies to all cylinders}

Individual expansion tiles need not grow: for example,
$\varphi_0^n(\A)=\A$ when $\alpha=1$. What is needed is a bound on the
\emph{density} of boundaries in long expanded intervals.

\begin{lemma}\label{lem:growth}
There is $c>1$, depending only on the alphabet, such that for every fixed
depth $k$, the upper density of depth-$k$ tile boundaries in long intervals
of any smooth recoded word is at most $c^{-k}$. One can take $c=3$ when
$\alpha\ge3$, and
\[
 c=1+\frac{\beta-1}{2(\beta+1)}
\]
when $\alpha=1$. The estimate is uniform in the word and its directive.
\end{lemma}

\begin{proof}
If $\alpha\ge3$, every one-level expansion multiplies length by at least
three. If $\alpha=1$, let $W$ be an interval of $n$ letters in a smooth
recoded word. Its length list is a factor of an ordinary smooth word.
Runs of $1$ in that list have length at most $\beta$. Partitioning into
blocks of length $\beta+1$ shows that the list contains at least
$\lfloor n/(\beta+1)\rfloor$ entries equal to $\beta$. Hence, for either
expansion,
\[
 |\varphi_i(W)|\ge n+(\beta-1)\left\lfloor\frac n{\beta+1}\right\rfloor
                      \ge cn\qquad(n\ge2(\beta+1)).
\]
Every intermediate expansion is again a factor of a smooth recoded word,
and its length is at least $n$. Thus a $k$-fold expansion of such a word
has length at least $c^kn$.

For an interval of length $N$ at the bottom, remove its two partial
depth-$k$ tiles. They have combined length at most $2\beta^k$. The
remaining complete tiles come from an interval of $n$ upper letters.
For fixed $k$, $n\to\infty$ with $N$, because tile lengths are at most
$\beta^k$. The length estimate gives $N\ge c^kn$ once $n$ is sufficiently
large. There are at most $n+1$ relevant boundaries, proving the claim.
\end{proof}

\begin{proposition}\label{prop:cylinders}
If compatible frequency chains for a directive are unique, $Y_\tau$ is
uniquely ergodic, and every finite-word frequency converges uniformly.
The same conclusions hold for $X_\tau$.
\end{proposition}

\begin{proof}
Fix a recoded word $w$ of length $r$ and an expansion depth $k$. For
$a\in\alphabet$, let $T_k(a)$ be its depth-$k$ tile and let $F_k(a)$ be
the number of occurrences of $w$ wholly contained in this tile. In a long
bottom interval, complete tiles are indexed by a long interval of the
upper row. By Lemma~\ref{lem:chains}, the letter frequencies in that row
converge uniformly to a common vector $\nu^{(k)}$. Therefore the number of
internal occurrences divided by the total length of complete tiles tends
uniformly to
\[
 a_k(w)=\frac{\sum_a\nu^{(k)}(a)F_k(a)}
                   {\sum_a\nu^{(k)}(a)|T_k(a)|}.
\]
Endpoint errors vanish for fixed $k$. Each tile boundary is crossed by at
most $r-1$ occurrences. Lemma~\ref{lem:growth} therefore puts all limit
points of the full frequency in
$[a_k(w),a_k(w)+(r-1)c^{-k}]$. These nested requirements force a single
common limit as $k\to\infty$. A contrary sequence of intervals would
contradict the same estimates, so convergence is uniform.

A compact subshift has an invariant probability measure: take a weak
limit of orbit averages, whose invariance follows by telescoping. For
any invariant measure, integrating the uniform averages of the cylinder
indicator $\mathbf1_{[w]}$ makes its cylinder probability equal to the
common limit. Cylinder sets determine Borel probabilities, so this
measure is unique. Lemma~\ref{lem:tower} gives unique ergodicity of
$X_\tau$. Uniform word frequencies on $X_\tau$ also follow either by the
same bounded-run count or by the usual compactness argument: a sequence
of nonconvergent interval averages would have a weak limit different
from the unique invariant measure.
\end{proof}

The preceding sections prove every positive unique-ergodicity assertion
of Theorem~\ref{thm:classification}. We now analyze the remaining directives.

\section{The two measures for an eventually one directive}

Throughout this section $\alpha=1$, $\beta=2m+1$ and $m\ge3$. First let
$\tau=1^\infty$. The incidence matrix of $\varphi_1$, whose columns count
the images of $\A,\B,\Cc,\D$, is
\begin{equation}\label{eq:matrix}
 M=\begin{pmatrix}
 0&0&m&0\\1&0&m+1&0\\0&1&0&m+1\\0&0&0&m
 \end{pmatrix}.
\end{equation}
Its upper-left block $Q$ has characteristic polynomial
$(t+1)(t^2-t-m)$. If $\lambda=(1+\sqrt{1+4m})/2$, positive right and left
eigenvectors for $Q$ at $\lambda$ are
\[
 (\lambda-1,\lambda,1)^{\mathsf T},\qquad
 (1,\lambda,\lambda^2).
\]
Its other eigenvalues, $-1$ and $1-\lambda$, have smaller modulus.
Consequently the normalized letter counts of
$\varphi_1^n(\A),\varphi_1^n(\B),\varphi_1^n(\Cc)$ converge to the first
vector $v^{(0)}$ in \eqref{eq:two-vectors}. This follows directly by
diagonalization, with positive leading coefficient for each of the three
coordinate seeds.

For $M$, the further eigenvalue $m$ is simple and larger in modulus than
the other three eigenvalues. Its right eigenvector
$(m,m+2,m,m-2)^{\mathsf T}$ is positive. The $\D$ count in
$\varphi_1^n(\D)$ is exactly $m^n$, so its leading coefficient is nonzero.
Normalized counts in these tiles converge to the second vector $v^{(1)}$
of \eqref{eq:two-vectors}. All four tile lengths tend to infinity.

\begin{lemma}\label{lem:tile-limits}
For each finite recoded word $w$, its frequency inside $\varphi_1^n(a)$
converges as $n\to\infty$. The limit is the same for $a=\A,\B,\Cc$;
denote it by $f_0(w)$. Denote the limit for $a=\D$ by $f_1(w)$.
There are invariant probabilities $\nu_0,\nu_1$ on $Y_{1^\infty}$ having
these cylinder probabilities.
\end{lemma}

\begin{proof}
Every letter occurs in some word of $Y$. Indeed, the derivative of a
smooth ordinary word contains both lengths, since it cannot be constant.
Thus each of the two lengths occurs in its recoding, in at least one
color; complementing the colors supplies the other color. For a given
seed $a$, choose a smooth row containing it. Expanding that row $n$ times
produces a smooth row with $n$ initial type ones and containing
$\varphi_1^n(a)$.

Fix an inner depth $k$. Decompose $\varphi_1^n(a)$ into the depth-$k$
tiles indexed by $\varphi_1^{n-k}(a)$. The normalized upper counts
converge to $v^{(0)}$ for the first three seeds and to $v^{(1)}$ for the
fourth. The argument of Proposition~\ref{prop:cylinders}, using
Lemma~\ref{lem:growth}, puts the lower and upper limiting frequencies
within an interval of length $(|w|-1)c^{-k}$ determined only by the
corresponding vector and the four inner tiles. Letting $k\to\infty$
proves existence of each limit, and its independence of the first three
seeds.

Take empirical orbit measures on the tile intervals in the smooth rows
just constructed. Their lengths tend to infinity, so every weak limit
is invariant. For every fixed $k$, all sufficiently late measures are
supported on the clopen set with first $k$ types equal to one. Thus the
limits are supported on $Y_{1^\infty}$. Their cylinder probabilities are
the limits just proved, giving $\nu_0$ and $\nu_1$. Their $\D$ probabilities
are $0$ and $(m-2)/(4m)>0$, respectively, so they are distinct.
\end{proof}

\begin{proposition}\label{prop:two}
Every invariant probability on $Y_{1^\infty}$ is a convex combination
of $\nu_0$ and $\nu_1$. These two measures are exactly its ergodic measures.
\end{proposition}

\begin{proof}
Fix a finite family of cylinder words. For depth $d$, form the vector of
their internal frequencies in each of the four tiles $\varphi_1^d(a)$.
By Lemma~\ref{lem:tile-limits}, these four vectors tend to two vectors:
three tend to the cylinder vector of $\nu_0$, and one tends to that of
$\nu_1$. Let $L_d=\min_a|\varphi_1^d(a)|$, which tends to infinity.

In any long interval of any row of $Y_{1^\infty}$, the internal-frequency
vector from complete depth-$d$ tiles is a convex combination of those
four tile vectors, weighted by their lengths. Endpoint errors vanish as
the interval grows with $d$ fixed. For a word of length $r$, the remaining
crossing error is at most $(r-1)/L_d$ in the limit. Integrate these interval
averages against any invariant probability $\mu$, and then let
$d\to\infty$. Its cylinder vector belongs to the segment joining those
of $\nu_0$ and $\nu_1$.

Include the one-letter cylinder $[\D]$ in every finite family. Its
probability determines the same mixture coefficient in every case,
namely $t=\mu([\D])/\nu_1([\D])$. Hence
$\mu([w])=(1-t)\nu_0([w])+t\nu_1([w])$ for every word $w$. Cylinders
determine the measure, so $\mu=(1-t)\nu_0+t\nu_1$. The two endpoints are
the only extreme invariant probabilities. The standard equivalence of
ergodicity and extremality gives the last assertion. For completeness,
a nontrivial invariant set splits a measure into two invariant conditional
probabilities; conversely, a nontrivial convex splitting of an ergodic
measure would give a nonconstant invariant Radon--Nikodym derivative.
\end{proof}

The ordinary means can also be computed exactly. Let
\[
 \ell=(1,1,2m+1,2m+1),\qquad
 c_0=(1,2m+1,1,2m+1)
\]
be the length and color row vectors. The sum of the ordinary symbols
encoded by a letter is $\ell c_0$ entrywise. Directly from the
substitutions,
\[
 \ell M=\bigl(\ell(a)c_0(a)\bigr)_{a\in\alphabet}.
\]
For an eigenvector frequency $v$ with eigenvalue $\theta$, the ordinary
mean under its tower measure is therefore
\[
 \frac{\sum_a\ell(a)c_0(a)v(a)}{\sum_a\ell(a)v(a)}
 =\frac{\ell Mv}{\ell v}=\theta.
\]
This gives $\lambda$ and $m$ for the two measures.

Finally suppose $\tau$ consists of a finite prefix followed by
$1^\infty$. Apply Lemma~\ref{lem:tower} once for each prefix symbol.
Each recognized expansion preserves the number of ergodic measures, so
$Y_\tau$ has exactly two. These also have distinct recoded frequency
pairs. Indeed, $H_\sigma$ is injective on $\mathcal D$: its nonzero second
coordinate determines $u$ from $v'=\sigma/(L-B_*u)$, and then its first
coordinate determines $v$. Thus a finite composition cannot identify
the two vectors. One more application of Lemma~\ref{lem:tower} gives
exactly two ergodic measures on $X_\tau$. Every directive with only
finitely many zeros is eventually one, so the classification is complete.
\qed

\end{document}